\documentclass[arxiv=true]{agn_article}

\usepackage{agn_all}
\RequirePackage{amsmath}
\RequirePackage{amssymb,wasysym}
\RequirePackage{amsfonts}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SO}{SO}
\newcommand{\GLp}{\GL^{\!+}}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Div}{Div}
\newcommand{\D}{\mathrm{D}}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}

\makeatletter
\renewcommand{\@article@correspondingtitle}{Corresponding human}
\makeatother

\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usetikzlibrary{arrows.meta,calc,patterns,decorations.pathmorphing}

\definecolor{figblue}{HTML}{1F5C99}\definecolor{figred}{HTML}{A23B2A}\definecolor{figgrey}{HTML}{666666}
\hypersetup{pdftitle={Non-uniqueness in isotropic polyconvex nonlinear elasticity under pure displacement boundary conditions}, pdfauthor={Laura De Lorenzis, Robert Martin, Patrizio Neff}}

\newif\ifshowhard
\showhardtrue
\definecolor{hardblue}{HTML}{0A46D2}
\ifshowhard\hypersetup{linkcolor=black,citecolor=black,urlcolor=black}\fi
\newcommand{\Mat}{\R^{3\times 3}}
\newcommand{\cof}{\operatorname{Cof}}
\newcommand{\ap}{.}% application of a linear or multilinear map to its arguments: \mathbb C\ap v, \D^{2}W(F)\ap(H,H)
\newcommand{\vdiv}{\operatorname{div}}% divergence of a vector field
\renewcommand{\dd}{\,\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\be}{\boldsymbol{e}}
\newcommand{\bn}{\boldsymbol{n}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\Y}{y}% the helical deformation
\newcommand{\Ymin}{y_{\text{min}}}
\newcommand{\cP}{\mathcal{P}}% the convex lift of a polyconvex energy: W(F)=\cP(\cM(F))
\newcommand{\Mp}{\mathbb{M}_{+}}

\newcommand{\Lz}{\Lambda_{0}}
\newcommand{\Lt}{\Lambda_{2}}
\newcommand{\Lang}{\Lambda_{t}}
\newcommand{\Lax}{\Lambda_{z}}

\newcommand{\nn}[1]{\norm{#1}}

\defineaffiliation{eth}{%
	Department of Mechanical and Process Engineering,
	ETH Zürich,
	Tannenstrasse 3,
	8092 Zürich,
	Switzerland%
}
\defineauthor{delorenzis}{Laura De Lorenzis}{eth}{ldelorenzis@ethz.ch}

\title{%\Large\bfseries
	Non-uniqueness
	in isotropic polyconvex nonlinear elasticity\\[2pt] under pure displacement boundary conditions\\[24.01pt] \normalsize\mdseries\itshape An AI solution, curated, edited, revised and communicated by\vspace*{-2.401em}}
\knownauthors[martin]{delorenzis,martin,neff}
\date{6 December 2026}

\begin{document}

\maketitle
%\vspace{-3.2em}
%\vspace{0.6em}

\begin{abstract}
\noindent In a well-known 2002 contribution, John Ball posed a number of open questions within the field of nonlinear elasticity theory, many of which remain unanswered today. One of the open problems was whether strict polyconvexity of the stored energy implies the uniqueness of equilibria of a homogeneous elastic body, which is assumed to be homeomorphic to a ball, whose deformation is prescribed on the entire boundary. Known counterexamples for general polyconvex integrands do not satisfy the constraints of nonlinear elasticity, i.e.~equal dimensions, positive Jacobian, and globally injective boundary values. Here, we construct an example of a three-dimensional deformation without self-interpenetration that satisfies the equations of equilibrium, but is not a minimiser with respect to an isotropic, strictly polyconvex energy of compressible Mooney--Rivlin type. The deformation is a smooth function with smooth boundary values on a convex reference body with analytic boundary, and its Jacobian is bounded below by a positive constant. In particular, under the same Dirichlet boundary conditions, it follows from the classical existence theory of nonlinear elasticity that a distinct energy minimiser exists. While it is not clear whether the minimiser is sufficiently regular to ensure that it solves the equations of equilibrium as well, the example demonstrates that for a general notion of a \enquote{solution} to the displacement boundary problem of hyperelasticity (which commonly admits energy minimisers \emph{or} equilibria), uniqueness cannot be guaranteed even for strictly polyconvex energy potentials.
\end{abstract}

{\small\linespread{0.98}\selectfont\tableofcontents}

\section{Introduction}\label{sec:intro}

Artificial intelligence is dramatically changing the way in which results in mathematics can be obtained. Here we report on experiments that we started in early November 2026.

We identified Ball's open Problem~8 \cite{Ball02} as a candidate problem, since it matches our joint expertise best (the last author had the good fortune to solve Ball's Problem~2, on anisotropic polyconvexity, almost a quarter of a century ago, together with J.~Schr\"oder \cite{SchroederNeff,SchroederNeffBalzani}). Moreover, the guiding presumption was that strict polyconvexity would not be sufficient for uniqueness in the pure Dirichlet problem (it is not). In this paper we have gathered all the ingredients that are used, in order to help the reader. The proof does not rely on techniques never seen before; rather, it combines known results
%in an ingenious way
with a surprising property of an elastic deformation of a block into a helix. The strictly polyconvex energy is likewise a rather simple object, so that many calculations can be carried out explicitly. We have adapted the notation and tried to streamline the presentation.

We believe that the result reported here is useful for a wider audience. On the one hand it answers a famous question of John Ball; on the other hand it reinforces the special role played by geometry and topology in nonlinear elasticity. With hindsight one can say that non-uniqueness is the natural \emph{modus operandi} of quasistatic nonlinear elasticity, and that it persists in the pure Dirichlet problem for bodies homeomorphic to a ball.

Non-uniqueness in nonlinear elasticity is a commonplace phenomenon; think of buckling, or of wrinkling under compressive loads. Figure~\ref{fig:classical} shows two classical examples: the buckling of a bar whose ends are pushed together, and the eversion of a tube, where the tube turned inside out is a second equilibrium of the unloaded body \cite{NedjarEtAl,agn_baaser2017eversion}. The very essence of nonlinear elasticity, as compared with linear elasticity, is to make such a response possible. While nonlinear elasticity has a long history, a remarkable mathematical breakthrough was achieved by Sir John Ball in his landmark paper \cite{Ball77}, which introduced the notion of polyconvexity and thereby allowed for proving the existence of global energy minimisers, under some technical conditions and in standard Sobolev spaces, for stored-energy functions that are realistic for elastic materials. If the elastic energy is strictly polyconvex, then it is easy to show that, for a homogeneous body and affine Dirichlet data, the homogeneous deformation is the unique global minimiser (Remark~\ref{rem:affine}).
%Leaving aside geometrical or topological obstructions,

In contrast to \emph{global minimisers}, the existence of multiple \emph{equilibria}, i.e.\ of distinct solutions to the corresponding Euler-Lagrange equations, has been demonstrated even under affine Dirichlet boundary conditions, but commonly depend on specific topological properties of the domain $\Omega$. A classical example \cite[Chapter~5]{Ciarlet} is that of an annulus (in the planar case) or a spherical shell (in the three-dimensional case): it is intuitively clear that distinct stable deformations should exist for rotations of the inner disc or sphere boundary by angles $2m\pi$ for $m\in\Z$ against a fixed outer boundary, all of which correspond to the same zero-displacement boundary conditions.

Ball's Problem~8 therefore asks whether a general Dirichlet problem on a body homeomorphic to a ball, with Dirichlet data that are the trace of a smooth diffeomorphism, admits a unique smooth solution in a class of locally injective mappings.
%The immediate expectation would be an affirmative answer. However, intuition without experience may be a poor guide, and perhaps it is only the lack of an example that lets us believe that the solution should be unique.

\begin{figure}[t]
\centering%
\includegraphics[height=.294\textwidth,trim={0 0 9.8cm 0},clip]{fig_classical.pdf}%
\qquad%
\raisebox{.98em}{\includegraphics[height=.2401\textwidth]{everted_tube.png}}%
\caption{Two classical examples of non-uniqueness in nonlinear elasticity; in both, a part of the boundary or the whole boundary is free of tractions. (a) Buckling (sketch): the ends of a slender bar are pushed together by a prescribed amount $\delta$. Beyond a critical value of\/ $\delta$ the straight compressed configuration (dashed) and two bent configurations, mirror images of each other, are equilibria for the same boundary conditions. (b) Eversion:
an elastic tube \enquote{turned inside out}, remaining in a non-affine equilibrium \cite{agn_baaser2017eversion}. Numerical experiments show that various hyperelastic models admit similar equilibrium states under zero-traction conditions \cite{NedjarEtAl}, in addition to the undeformed reference state.
}\label{fig:classical}
\end{figure}

\subsection{Ball's eighth open question}

Let $\Omega\subset\R^{3}$ be the reference configuration of a homogeneous hyperelastic body with stored-energy function $W$. In the absence of body forces, a deformation $\varphi\colon\overline\Omega\to\R^{3}$ with prescribed boundary values $g$ is an equilibrium if
\begin{equation}\label{eq:intro-bvp}
\Div \D W(\D\varphi)=0\quad\text{in }\Omega,\qquad \varphi=g\quad\text{on }\partial\Omega .
\end{equation}
If $W$ were a strictly convex function of the deformation gradient, \eqref{eq:intro-bvp} would have at most one solution; but convexity is incompatible with frame indifference and with the requirement that $W(F)\to\infty$ as $\det F\to0^{+}$. The notion of convexity is therefore weakened to \emph{polyconvexity} \cite{Ball77}, i.e.\ the requirement that $W(F)$ is a convex function of the minors $(F,\cof F,\det F)$. Polyconvexity, together with growth conditions, guarantees the existence of energy minimisers, and it is satisfied by many of the standard models of rubber elasticity.

In his list of open problems in nonlinear elasticity, Ball asked whether strict polyconvexity is sufficient for uniqueness: \emph{are sufficiently smooth equilibrium solutions of pure displacement boundary-value problems unique when the body is homogeneous, $W$ is strictly polyconvex and $\Omega$ is homeomorphic to a ball?} \cite[Problem~8]{Ball02}. In a later survey Ball restated the question for minimisers as well as for smooth equilibria and remarked that the answer to the problem as stated is probably negative \cite[Section~1.4]{Ball10}.

The restriction to bodies homeomorphic to a ball, that is, to bodies whose closure can be mapped onto a closed ball by a continuous map with a continuous inverse, excludes a non-uniqueness of purely topological origin. If the body has a hole through it, as an annulus in the plane or a tube in space, the outer boundary can be turned $m$ times around the hole relative to the inner boundary and brought back to its original position. The resulting deformation has the same boundary values as the identity. But it cannot be transformed continuously into the identity, or into the deformation with a different number of turns, as long as the boundary values are kept fixed and the material is not torn: the deformations with these boundary values fall into different \emph{homotopy classes}, labelled by the integer $m$. Post and Sivaloganathan \cite{PostSiva} studied the homotopy classes of deformations and their behaviour under weak convergence, and obtained in this way infinitely many local minimisers of a polyconvex energy for a pure displacement problem on a nonconvex domain, in two and in three dimensions. On a body homeomorphic to a ball, and in particular on every convex body, all deformations with given boundary values belong to one and the same class,
so that non-uniqueness, if it occurs there, must have a different cause.

\subsection{A non-minimizing equilibrium}\label{sec:answer}

%The answer is negative, in the setting of three-dimensional nonlinear elasticity and for an isotropic material.
Let $\Omega\subset\R^{3}$ be the convex body with analytic boundary defined in \eqref{eq:Omega}, a rounded box, and let
\[
W_{0}(F)=\begin{cases}\tfrac12|F|^{2}+\tfrac{\varepsilon}{2}|\cof F|^{2}+\tfrac12(\det F)^{2}+\beta(\det F)&\text{if }\det F>0,\\[2pt] +\infty&\text{otherwise,}\end{cases}
\]
with the small constant $\varepsilon>0$ of \eqref{eq:constants} and a smooth convex barrier $\beta$ that vanishes for $\det F\ge1$ and blows up as $\det F\to0^{+}$. This energy is smooth on $\GLp(3)$, objective, isotropic, strictly polyconvex and coercive (Proposition~\ref{prop:W0}).

\begin{theorem}\label{thm:main}
There are smooth embedded boundary values $g\colon\partial\Omega\to\R^{3}$ for which the pure displacement problem \eqref{eq:intro-bvp} with $W=W_{0}$ has
a smooth solution $\Y\in C^{\infty}(\overline\Omega;\R^{3})$ that is \emph{not} a local minimiser. Since $W_0$ is polyconvex and coercive, there exists a \emph{distinct} global minimiser $\Ymin$ under the same boundary conditions.
\end{theorem}

The boundary values and the solution $\Y$ are given explicitly in Section~\ref{sec:helix}, while the existence of a global minimiser follows directly from classical results \cite{Ball77}.
The energy $W_{0}$ is not stress free at the reference configuration, but this is a matter of normalisation: after subtraction of a constant and of a null Lagrangian, which changes neither the energy of deformations under fixed Dirichlet boundary conditions nor the equilibrium equations or their solutions, $W_{0}$ becomes a nonnegative energy of compressible Mooney--Rivlin type that vanishes exactly on the rotations, with Lam\'e moduli $\mu=1+\varepsilon$ and $\lambda=0$ (Proposition~\ref{prop:MR}).

All conditions of Problem~8 are satisfied: the body is homogeneous, its reference configuration is convex and therefore homeomorphic to a ball, and the energy is strictly polyconvex. In addition, the material is isotropic and the energy tends to infinity as $\det F\to0^{+}$; the boundary values are embedded;
and the solution is orientation-preserving and globally injective, so that the non-uniqueness is not caused by self-penetration of the body or by its topology. Thus strict polyconvexity does not imply uniqueness of solutions to the pure displacement problem on a body homeomorphic to a ball.

\subsection{Prior results}\label{sec:prior}

\paragraph{Non-uniqueness.} Spadaro \cite{Spadaro} answered the question in the generality in which it was posed: using ideas from the theory of minimal surfaces he gave several examples of non-uniqueness for strictly polyconvex integrands, the main one being a boundary value problem with at least two global minimisers that are analytic up to the boundary. These examples do not have the features required of deformations of an elastic solid. As pointed out in \cite{Ball10}, the examples with globally injective boundary values are maps from a two-dimensional domain into $\R^{3}$, and it is not clear how to extend them to maps between domains of equal dimension, $n=2$ or $3$, with globally injective boundary values; and, as noted in \cite{Dengler}, the counterexamples rely on the determinant taking negative values, which is excluded for an energy that is infinite when $\det F\le0$. The local minimisers of Post and Sivaloganathan \cite{PostSiva} described above lie in different homotopy classes and require a body with nontrivial topology. The question for nonlinear elasticity proper---a three-dimensional body homeomorphic to a ball, an energy that blows up as $\det F\to0^{+}$, embedded boundary values, and globally injective, orientation-preserving solutions---has remained open, for smooth equilibria and for minimisers.
%This paper settles it for smooth equilibria.

\paragraph{Uniqueness.} John \cite{John} proved uniqueness of equilibria with prescribed boundary displacements among deformations with uniformly small strains; see \cite{SpectorSpector} for recent refinements. Knops and Stuart \cite{KnopsStuart} proved that on a star-shaped body with affine boundary values the affine deformation is the only smooth equilibrium, for energies that are rank-one convex and strictly quasiconvex. Sivaloganathan and Spector \cite{SivaSpector} gave hypotheses under which a given equilibrium is the unique absolute minimiser of the energy; they involve uniform polyconvexity and pointwise bounds on derivatives of the stored energy, evaluated at this equilibrium. These results delimit the possible counterexamples: by John's theorem they must involve large strains; by the theorem of Knops and Stuart, on a star-shaped body the boundary values cannot be affine; and a deformation that satisfies the hypotheses of Sivaloganathan and Spector cannot be one of two minimisers. None of these results requires that one of the solutions be unstable.
Table~\ref{tab:prior} summarises how these results relate to the construction of this paper.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}p{0.294\textwidth}p{0.68\textwidth}@{}}
\toprule
Result&Relation to the helical construction\\
\midrule
John \cite{John}; Spector and Spector \cite{SpectorSpector}&Uniqueness for sufficiently small strains. (The helical equilibrium considered here involves volume ratios between $10^{2}$ and $3\times10^{7}$.)\\[1.47em]
Knops and Stuart \cite{KnopsStuart}&Star-shaped bodies, but affine boundary values.%
\\[.49em]
Post and Sivaloganathan \cite{PostSiva}&Infinitely many local minimisers, distinguished by their homotopy class, on a nonconvex domain. Here the reference body is convex, and the two solutions are arbitrarily close to each other.\\[2.94em]
Spadaro \cite{Spadaro}&Non-uniqueness of smooth equilibria and of minimisers for strictly polyconvex integrands, without the constraints of nonlinear elasticity (equal dimensions, positive determinant, globally injective boundary values).
%Here all of these hold, in three dimensions.
\\[2.94em]
Sivaloganathan and Spector \cite{SivaSpector}&Sufficient conditions at a given equilibrium for it to be the unique minimiser. Strict polyconvexity alone does not provide them; the helix violates them.\\
\bottomrule
\end{tabular}
\caption{Prior results and their relation to the present construction.}\label{tab:prior}
\end{table}

\begin{figure}[!t]
\centering
\includegraphics[width=0.96\textwidth]{fig_mapping.pdf}
\caption{The reference configuration and the helical deformation, not to scale. Left: the reference body is a rectangular block in Cartesian coordinates $x=(x_{1},x_{2},x_{3})$; because of the roles they play after the deformation, the three coordinates are called $(r,t,z)$ throughout the paper. Right: its image under $\Y(r,t,z)=(r\cos t,\,r\sin t,\,kt+z)^{\top}$. Lines in the direction of $x_{1}=r$ become radial segments, lines in the direction of $x_{2}=t$ become helices of pitch $2\pi k$ around the axis $\be_{3}$, and lines in the direction of $x_{3}=z$ remain parallel to the axis. Corresponding edges and faces carry the same colour; the thin lines are the material lines $t=\mathrm{const}$, an eighth of a turn apart. The block is shown winding twice around the axis; in the construction it winds a little more than four times, and its axial width is slightly smaller than the pitch, so that successive turns do not touch.}\label{fig:mapping}
\end{figure}

\subsection{Summary of the approach}

%\emph{An explicit unstable equilibrium.}
In Cartesian material coordinates $(r,t,z)$, the map $\Y(r,t,z)=(r\cos t,r\sin t,kt+z)^{\top}$ wraps a rectangular slab into a helicoidal staircase (Figure~\ref{fig:mapping}). Its Jacobian is $r$, and for the energy $W_{0}$ it is an exact equilibrium: the inward force of the stretched circumferential fibres is balanced by the gradient of the pressure-like stress generated by the term $\frac12(\det F)^{2}$. The same gradient makes the configuration unstable against a horizontal displacement field that rotates at half the angular rate of the helix, provided the body winds several times around the axis. The pitch $k$ ensures that the deformation is globally injective and that the unstable field is \enquote{cheap} in the axial direction.

\section{Preliminaries}\label{sec:tools}

Throughout, we denote by $\D$ and $\D^{2}$ the first and second derivatives of fields on $\Omega$ as well as of functions of matrices. A low dot denotes the application of a linear or multilinear map to its arguments: $F\ap x$ for a matrix and a vector, $\mathbb C\ap H$ for a fourth-order tensor and a matrix, and $\D W(F)\ap H=\langle\D W(F),H\rangle$, $\D^{2}W(F)\ap(H,H)$ for derivatives and their increments; products of matrices, and differential operators or projections acting on fields, are written without a dot. Increments of deformation gradients are denoted by $H$, and the derivative of the cofactor matrix is written out as $\D\cof(F)\ap H$. Further, $\abs{\,.\,}$ is the Euclidean norm of vectors and the Frobenius norm of matrices, $\langle A,B\rangle=\tr(A^{\top}B)$ is the scalar product of matrices and $\langle a,b\rangle$ that of vectors, $\id$ is the second-order unit tensor, $\nn{\,.\,}$ is the norm of $L^{2}(\Omega)$, and all energies are normalised so that the coefficient of $\frac12|F|^{2}$ in $W_{0}$ is one.

\subsection{Deformations, energies and equilibrium}\label{sec:setting}

Let $\Omega\subset\R^{3}$ be a bounded domain with smooth boundary. A \emph{deformation} is a map $\varphi\colon\overline\Omega\to\R^{3}$ with gradient $F=\D\varphi$, $F_{i\alpha}=\partial \varphi_{i}/\partial x_{\alpha}$, and Jacobian $J=\det F$. The body is homogeneous and hyperelastic with stored-energy function $W\colon\Mat\to\R\cup\{+\infty\}$, finite and smooth on $\GLp(3)=\{F\in\Mat\mid\det F>0\}$ and equal to $+\infty$ elsewhere. The total energy is
\begin{equation}\label{eq:energy}
I[\varphi]=\int_{\Omega}W(\D\varphi)\dd x ,
\end{equation}
and the first Piola--Kirchhoff stress at the deformation gradient $F$ is the derivative $\D W(F)$, the matrix with the entries $\partial W/\partial F_{i\alpha}$; we do not introduce a separate symbol for it. With no body forces and the deformation prescribed on the whole boundary, the equilibrium problem reads
\begin{equation}\label{eq:bvp}
\Div\D W(\D\varphi)=0\quad\text{in }\Omega,\qquad \varphi=g\quad\text{on }\partial\Omega ,
\end{equation}
where the divergence of a matrix field $\Pi$ is taken row-wise, $(\Div\Pi)_{i}=\partial_{\alpha}\Pi_{i\alpha}$ (summation over repeated indices); the divergence of a vector field $w$ is written $\vdiv w=\partial_{\alpha}w_{\alpha}$. The weak form is
\[
\int_{\Omega}\langle\D W(\D\varphi),\D\vartheta\rangle\dd x=0\qquad\text{for all smooth $\vartheta$ vanishing on $\partial\Omega$;}
\]
here $\langle A,B\rangle=\tr(A^{\top}B)$ is the scalar product of matrices and $|A|=\langle A,A\rangle^{1/2}$ is the Frobenius norm; the scalar product of two vectors $a,b\in\R^{3}$ is written $\langle a,b\rangle$ as well. The Cauchy stress is $\sigma=J^{-1}\,\D W(F)\,F^{\top}$.

The energy is \emph{objective} if $W(QF)=W(F)$ and \emph{isotropic} if $W(FQ)=W(F)$ for all $Q\in\SO(3)$.

\subsection{Minors and polyconvexity}

For $F\in\Mat$ with columns $F_{1},F_{2},F_{3}$ the cofactor matrix is
\begin{equation}\label{eq:cofcolumns}
\cof F=\bigl(F_{2}\times F_{3}\;\big|\;F_{3}\times F_{1}\;\big|\;F_{1}\times F_{2}\bigr),
\end{equation}
so that $F^{\top}\cof F=(\det F)\id$, $\cof F=(\det F)F^{-\top}$ for invertible $F$, and $\cof(FG)=\cof F\,\cof G$. The entries of $\cof F$ are quadratic and $\det F$ is cubic in $F$; expanding gives, for all $F,H\in\Mat$,
\begin{align}
\cof(F+H)&=\cof F+\D\cof(F)\ap H+\cof H, \label{eq:cofexp}\\
\det(F+H)&=\det F+\langle\cof F,H\rangle+\langle F,\cof H\rangle+\det H, \label{eq:detexp}
\end{align}
where the derivative $\D\cof(F)\ap H$ of the cofactor matrix at $F$ in the direction $H$ is bilinear and symmetric in $(F,H)$; by \eqref{eq:cofcolumns},
\begin{equation}\label{eq:LFA}
\D\cof(F)\ap H=\bigl(F_{2}\times H_{3}+H_{2}\times F_{3}\;\big|\;F_{3}\times H_{1}+H_{3}\times F_{1}\;\big|\;F_{1}\times H_{2}+H_{1}\times F_{2}\bigr).
\end{equation}
For invertible $F$ one can differentiate the product $\cof F=(\det F)F^{-\top}$ instead, which gives the equivalent formula (see, e.g., \cite{NeffDiss})
\[
\D\cof(F)\ap H=\langle\cof F,H\rangle\,F^{-\top}-\cof F\,H^{\top}F^{-\top}=\bigl(\langle\cof F,H\rangle\id-\cof F\,H^{\top}\bigr)F^{-\top}.
\]
We also note that
\[
\D\det(F)\ap H=\langle\cof F,H\rangle,\qquad\D^{2}\det(F)\ap(H,H)=2\langle F,\cof H\rangle,\qquad3\det H=\langle H,\cof H\rangle .
\]

We write $\cM(F)=(F,\cof F,\det F)$ for the list of minors and define
\[
\Mp:=\Mat\times\Mat\times(0,\infty),
\]
the set of triples $\mathsf m=(F,K,j)$ in which $K$ and $j$ are \emph{independent} variables standing for $\cof F$ and $\det F$.

\begin{definition}\label{def:polyconvex}
$W$ is \emph{polyconvex} if there is a convex function $\cP\colon\Mat\times\Mat\times\R\to\R\cup\{+\infty\}$, called a \emph{lift} of $W$, with $W(F)=\cP(\cM(F))$ for all $F$. It is \emph{strictly polyconvex} if $\cP$ can be chosen finite and strictly convex on the convex set $\Mp$ (and $+\infty$ for $j\le 0$).
\end{definition}

The following elementary inequalities will be used; see, e.g., Hartmann and Neff \cite{HartmannNeff}.

\begin{lemma}\label{lem:toolkit}
For all $F,H\in\Mat$,
\[
|\cof F|\le\frac{|F|^{2}}{\sqrt3},\qquad|\det F|\le\frac{|F|^{3}}{3^{3/2}},\qquad|\D\cof(F)\ap H|^{2}\le 2|F|^{2}|H|^{2},
\]
and for $\det F>0$
\begin{equation}\label{eq:amgm}
|F|^{2}\ge 3(\det F)^{2/3},\qquad |\cof F|^{2}\ge 3(\det F)^{4/3},
\end{equation}
with equality in \eqref{eq:amgm} exactly when the three singular values of $F$ coincide.
\end{lemma}

\begin{proof}
Let $\sigma_{1},\sigma_{2},\sigma_{3}\ge0$ be the singular values of $F$. Then $|F|^{2}=\sum\sigma_{i}^{2}$, $|\cof F|^{2}=\sigma_{1}^{2}\sigma_{2}^{2}+\sigma_{2}^{2}\sigma_{3}^{2}+\sigma_{3}^{2}\sigma_{1}^{2}$ and $|\det F|=\sigma_{1}\sigma_{2}\sigma_{3}$. The inequality $ab+bc+ca\le\frac13(a+b+c)^{2}$ gives $|\cof F|\le|F|^{2}/\sqrt3$, and the inequality between arithmetic and geometric means, applied to $(\sigma_{i}^{2})$ and to $(\sigma_{i}^{2}\sigma_{j}^{2})$, gives $|\det F|\le|F|^{3}/3^{3/2}$ and \eqref{eq:amgm}, with equality exactly for $\sigma_{1}=\sigma_{2}=\sigma_{3}$. Finally, by \eqref{eq:LFA} and $|a\times b+c\times d|^{2}\le2|a|^{2}|b|^{2}+2|c|^{2}|d|^{2}$,
\[
|\D\cof(F)\ap H|^{2}\le2\sum_{\alpha\neq\beta}|F_{\alpha}|^{2}|H_{\beta}|^{2}\le2|F|^{2}|H|^{2}.\qedhere
\]
\end{proof}

\subsection{Null Lagrangians}

The minors of a gradient are divergences. This has three consequences that drive the whole paper: the integral of a minor depends only on the boundary values, a weighted integral of a minor can be integrated by parts, and adding an affine function of $\det F$ to the energy does not change the Dirichlet problem.

\begin{lemma}\label{lem:null}
Let $v\in C^{2}(\overline\Omega;\R^{3})$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Piola identity)} $\Div\cof\D v=0$, that is $\partial_{\alpha}(\cof\D v)_{i\alpha}=0$ for $i=1,2,3$.
\item Every $2\times2$ minor is a divergence: for all indices $i,j$ and $\alpha\neq\beta$,
\begin{equation}\label{eq:minordiv}
v_{i,\alpha}v_{j,\beta}-v_{i,\beta}v_{j,\alpha}=\partial_{\alpha}\bigl(v_{i}v_{j,\beta}\bigr)-\partial_{\beta}\bigl(v_{i}v_{j,\alpha}\bigr)=\vdiv w ,
\end{equation}
where $w$ is the vector field with the components $w_{\alpha}=v_{i}v_{j,\beta}$ and $w_{\beta}=-v_{i}v_{j,\alpha}$, the remaining component being zero. For example, for $i=\alpha=1$ and $j=\beta=2$,
\[
v_{1,1}v_{2,2}-v_{1,2}v_{2,1}=\partial_{1}\bigl(v_{1}v_{2,2}\bigr)-\partial_{2}\bigl(v_{1}v_{2,1}\bigr)=\vdiv\bigl(v_{1}v_{2,2},\,-v_{1}v_{2,1},\,0\bigr)^{\top}.
\]
\item $3\det\D v=\vdiv\bigl((\cof\D v)^{\top}\ap v\bigr)$.
\item If $c\in C^{1}(\overline\Omega)$ and $v\in H^{1}_{0}(\Omega;\R^{3})$, then for every entry of the cofactor matrix
\begin{equation}\label{eq:weightedminor}
\Bigl|\int_{\Omega}c\,(\cof\D v)_{i\alpha}\dd x\Bigr|\le 2\,\nn{\D c}_{L^{\infty}}\nn{v}_{L^{2}}\nn{\D v}_{L^{2}} ;
\end{equation}
in particular $\int_{\Omega}\cof\D v\dd x=0$. If $v\in W^{1,3}_{0}(\Omega;\R^{3})$, then also $\int_{\Omega}\det\D v\dd x=0$ and $\bigl|\int_{\Omega}c\det\D v\dd x\bigr|\le\frac13\nn{\D c}_{L^{\infty}}\int_{\Omega}|v|\,|\cof\D v|\dd x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(ii) follows by expanding the right-hand side: the two terms $v_{i}v_{j,\beta\alpha}$ cancel. (i) Each entry of $\cof\D v$ is, up to sign, a $2\times2$ minor; for instance $(\cof\D v)_{1\alpha}=\epsilon_{\alpha\beta\gamma}v_{2,\beta}v_{3,\gamma}$, whose divergence $\epsilon_{\alpha\beta\gamma}(v_{2,\beta\alpha}v_{3,\gamma}+v_{2,\beta}v_{3,\gamma\alpha})$ vanishes because second derivatives are symmetric and $\epsilon$ is antisymmetric. (iii) By (i), $\partial_{\alpha}\bigl(v_{i}(\cof\D v)_{i\alpha}\bigr)=v_{i,\alpha}(\cof\D v)_{i\alpha}=\langle\D v,\cof\D v\rangle=3\det\D v$. (iv) For smooth $v$ with compact support, write the entry as a minor, use \eqref{eq:minordiv} and integrate by parts:
\[
\int_{\Omega}c\,(v_{i,\alpha}v_{j,\beta}-v_{i,\beta}v_{j,\alpha})\dd x=-\int_{\Omega}\bigl(\partial_{\alpha}c\;v_{i}v_{j,\beta}-\partial_{\beta}c\;v_{i}v_{j,\alpha}\bigr)\dd x ,
\]
which is bounded by $2\nn{\D c}_{\infty}\nn v_{2}\nn{\D v}_{2}$. Both sides are continuous in $v$ with respect to the $H^{1}$ norm, so the estimate extends to $H^{1}_{0}$ by density; $c\equiv1$ gives $\int\cof\D v=0$. The statements for the determinant follow in the same way from (iii), using that $v\mapsto\det\D v$ is continuous from $W^{1,3}$ to $L^{1}$.
\end{proof}

\begin{corollary}[Averages of minors]\label{cor:averages}
Let $F_{0}\in\Mat$, $b\in\R^{3}$ and $\varphi\in W^{1,3}(\Omega;\R^{3})$ with $\varphi(x)=F_{0}\ap x+b$ on $\partial\Omega$. Then
\[
\frac1{|\Omega|}\int_{\Omega}\cM(\D\varphi)\dd x=\cM(F_{0}).
\]
\end{corollary}

\begin{proof}
Write $\D\varphi=F_{0}+\D v$ with $v\in W^{1,3}_{0}$. Then $\int\D v=0$, and by \eqref{eq:cofexp}, \eqref{eq:detexp} and Lemma~\ref{lem:null}(iv) all terms containing $v$ integrate to zero, because $\D\cof(F_{0})$ and $\langle\cof F_{0},\cdot\,\rangle$, $\langle F_{0},\cdot\,\rangle$ are constant linear maps.
\end{proof}

\begin{remark}[Affine boundary values]\label{rem:affine}
Corollary~\ref{cor:averages} is the classical reason why strict polyconvexity gives uniqueness for homogeneous boundary values \cite{Ball77,KnopsStuart}. Let $W$ be strictly polyconvex with lift $\cP$, that is, $W(F)=\cP(\cM(F))$, let $\det F_{0}>0$, and let $\varphi\in W^{1,3}(\Omega;\R^{3})$ be a deformation of finite energy with the affine boundary values $F_{0}\ap x+b$. By the corollary and Jensen's inequality for the convex function $\cP$,
\begin{equation}\label{eq:jensen}
\frac1{|\Omega|}\int_{\Omega}W(\D\varphi)\dd x=\frac1{|\Omega|}\int_{\Omega}\cP\bigl(\cM(\D\varphi)\bigr)\dd x\ge\cP\bigl(\cM(F_{0})\bigr)=W(F_{0}).
\end{equation}
Because $\cP$ is strictly convex, equality in \eqref{eq:jensen} requires $\cM(\D\varphi)$ to be constant almost everywhere, that is, $\D\varphi=F_{0}$ and $\varphi(x)=F_{0}\ap x+b$. Hence the homogeneous deformation is the unique minimiser of the energy among all deformations in $W^{1,3}$ with its boundary values. For non-affine boundary values the averages of the minors are still determined by the boundary values, but no constant gradient is compatible with them, and Jensen's inequality yields only a lower bound that is not attained.
\end{remark}

\begin{corollary}[Energies with the same Dirichlet problem]\label{cor:sameproblem}
Let $c_{0},c_{1}\in\R$ and $W'(F)=W(F)+c_{0}+c_{1}\det F$. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\D W'(F)=\D W(F)+c_{1}\cof F$, so $W$ and $W'$ have the same smooth solutions of \eqref{eq:bvp} for every $g$;
\item $I'[\varphi]-I[\varphi]$ takes the same value for all $\varphi\in W^{1,3}$ with the same boundary values, so $I$ and $I'$ have the same minimisers in each Dirichlet class and the same second variations in directions vanishing on $\partial\Omega$;
\item the Cauchy stresses differ by the constant hydrostatic tensor $c_{1}\id$;
\item $W'$ is (strictly) polyconvex if and only if $W$ is.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) $\D\det=\cof$ and the Piola identity. (ii) $\int_{\Omega}\det\D\varphi\dd x$ depends only on the boundary values: if $\varphi_{1}=\varphi_{2}$ on $\partial\Omega$, apply \eqref{eq:detexp} with $F=\D\varphi_{1}$ and $H=\D v$, $v=\varphi_{2}-\varphi_{1}$. After an integration by parts the terms $\langle\cof\D\varphi_{1},\D v\rangle$ and $\langle\D\varphi_{1},\cof\D v\rangle$ integrate to zero by the Piola identity, applied to $\varphi_{1}$ and to $v$ respectively, and $\int\det\D v=0$ by Lemma~\ref{lem:null}(iv) (first for smooth maps, then by density). (iii) $J^{-1}(c_{1}\cof F)F^{\top}=c_{1}\id$. (iv) The lifts differ by the affine function $c_{0}+c_{1}j$.
\end{proof}

\subsection{Second variation and ellipticity}

Let $\varphi$ be a smooth equilibrium with $\det\D\varphi>0$. Its \emph{second variation} is the quadratic form
\begin{equation}\label{eq:secondvar}
q_{\varphi}(v)=\frac{\dd^{2}}{\dd t^{2}}I[\varphi+t v]\Big|_{t=0}=\int_{\Omega}\D^{2}W(\D\varphi)\ap(\D v,\D v)\dd x,\qquad v\in H^{1}_{0}(\Omega;\R^{3}).
\end{equation}
If $q_{\varphi}(v)<0$ for some $v$, then $\varphi$ is not a local minimiser of $I$ among deformations with its boundary values. The energy of this paper is built from
\begin{equation}\label{eq:Wquad}
W_{\mathrm{q}}(F)=\tfrac12|F|^{2}+\tfrac{\varepsilon}{2}|\cof F|^{2}+\tfrac12(\det F)^{2},\qquad\varepsilon\ge0 .
\end{equation}

\begin{lemma}\label{lem:D2W}
For all $F,H\in\Mat$,
\begin{align}
\D W_{\mathrm q}(F)\ap H&=\langle F,H\rangle+\varepsilon\,\langle\cof F,\D\cof(F)\ap H\rangle+(\det F)\,\langle\cof F,H\rangle\notag\\
&=\bigl\langle F+\varepsilon\,F\bigl(\tr(F^{\top}F)\id-F^{\top}F\bigr)+(\det F)\cof F,\,H\bigr\rangle, \label{eq:DWq}\\
\D^{2}W_{\mathrm q}(F)\ap(H,H)&=|H|^{2}+\varepsilon\bigl(|\D\cof(F)\ap H|^{2}+2\langle\cof F,\cof H\rangle\bigr)\notag\\
&\quad+\langle\cof F,H\rangle^{2}+2\det F\,\langle F,\cof H\rangle. \label{eq:D2Wq}
\end{align}
If $H=a\otimes n$ has rank one, then $\cof H=0$ and
\begin{equation}\label{eq:LH}
\D^{2}W_{\mathrm q}(F)\ap(a\otimes n,a\otimes n)=|a|^{2}|n|^{2}+\varepsilon|\D\cof(F)\ap(a\otimes n)|^{2}+\langle\cof F,a\otimes n\rangle^{2}\ge|a|^{2}|n|^{2}.
\end{equation}
Moreover
\begin{equation}\label{eq:cofbound}
\bigl||\D\cof(F)\ap H|^{2}+2\langle\cof F,\cof H\rangle\bigr|\le 3|F|^{2}|H|^{2}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:cofexp}, $\frac12|\cof(F+t H)|^{2}=\frac12|\cof F+t\D\cof(F)\ap H+t^{2}\cof H|^{2}$, whose first derivative at $t=0$ is $\langle\cof F,\D\cof(F)\ap H\rangle$, as in the first line of \eqref{eq:DWq}, and whose second derivative is $|\D\cof(F)\ap H|^{2}+2\langle\cof F,\cof H\rangle$. The first derivative equals $\bigl\langle F\bigl(\tr(F^{\top}F)\id-F^{\top}F\bigr),H\bigr\rangle$, as one sees by differentiating the identity $|\cof F|^{2}=\frac12\bigl[(\tr F^{\top}F)^{2}-\tr\bigl((F^{\top}F)^{2}\bigr)\bigr]$. By \eqref{eq:detexp}, $\frac12\det(F+t H)^{2}$ has first derivative $\det F\,\langle\cof F,H\rangle$ and second derivative $\langle\cof F,H\rangle^{2}+2\det F\,\langle F,\cof H\rangle$ at $t=0$. This proves \eqref{eq:DWq} and \eqref{eq:D2Wq}. A rank-one matrix has vanishing cofactor matrix by \eqref{eq:cofcolumns}, which gives \eqref{eq:LH}. Finally \eqref{eq:cofbound} follows from Lemma~\ref{lem:toolkit}: $|\D\cof(F)\ap H|^{2}\le2|F|^{2}|H|^{2}$ and $2|\langle\cof F,\cof H\rangle|\le\frac23|F|^{2}|H|^{2}$.
\end{proof}

Inequality \eqref{eq:LH} is the (strong) \emph{Legendre--Hadamard condition} with constant one: the linearised equations at any deformation are a strongly elliptic system. It is the only form of positivity that the second derivative of a polyconvex energy has in general; the last term in \eqref{eq:D2Wq} has no sign, and it is this term that will produce instability.

\section{A helical equilibrium and its instability}\label{sec:helix}

Here and throughout, we fix the constants
\begin{equation}\label{eq:constants}
k=10,\qquad a=100,\qquad R=a\,\ee^{4\pi}\approx2.87\times10^{7},\qquad\varepsilon=\frac{1}{1000\,(R^{2}+102)}\approx1.2\times10^{-18}\,,
\end{equation}
which relate to both the considered deformation and the hyperelastic energy: as will be discussed below, $k$ is the pitch of a helix (the height of the ``staircase'', with one full turn rising by $2\pi k$), $(a,R)$ its radial range, and $\varepsilon$ the coefficient of a small cofactor term in the energy potential.

\subsection{The hyperelastic model}

In the following, we consider the energy function
\begin{equation}\label{eq:W0}
W_{0}(F)=\begin{cases}\tfrac12|F|^{2}+\tfrac{\varepsilon}{2}|\cof F|^{2}+\tfrac12(\det F)^{2}+\beta(\det F)&\text{if }\det F>0,\\[2pt] +\infty&\text{otherwise}\end{cases}
\end{equation}
where the \emph{barrier}
\begin{equation}\label{eq:beta}
\beta(s)=\int_{s}^{1}(\nu-s)\,\nu^{-3}\,\ee^{-1/(1-\nu)}\dd\nu\quad(0<s<1),\qquad\beta(s)=0\quad(s\ge1),
\end{equation}
penalises compression and is inactive in dilated states, as shown in Figure~\ref{fig:barrier}.

\begin{lemma}\label{lem:beta}
$\beta\in C^{\infty}(0,\infty)$, $\beta\ge0$, $\beta'\le0$, and $\beta''(s)=s^{-3}\ee^{-1/(1-s)}>0$ for $0<s<1$. Moreover
\[
\ee^{-2}\Bigl(\frac1{2s}-2\Bigr)\le\beta(s)\le\frac1{2s}\qquad(0<s\le\tfrac12).
\]
\end{lemma}

\begin{proof}
For $0<s<1$ differentiation under the integral sign gives $\beta'(s)=-\int_{s}^{1}\nu^{-3}\ee^{-1/(1-\nu)}\dd\nu$ (the boundary term vanishes because the integrand vanishes at $\nu=s$) and then $\beta''(s)=s^{-3}\ee^{-1/(1-s)}$. The function $\ee^{-1/(1-s)}$ and all its derivatives tend to zero as $s\uparrow1$, and $\beta(1)=\beta'(1)=0$, so $\beta$ is smooth across $s=1$. Since $\ee^{-1/(1-\nu)}\le1$, $\beta(s)\le\int_{s}^{1}(\nu-s)\nu^{-3}\dd\nu=\frac1{2s}-1+\frac s2\le\frac1{2s}$. For $s\le\frac12$ we restrict the integral to $(s,\frac12)$, where $\ee^{-1/(1-\nu)}\ge\ee^{-2}$, and obtain $\beta(s)\ge\ee^{-2}\bigl(\frac1{2s}-2+2s\bigr)$.
\end{proof}

\begin{figure}[!ht]
\centering
\includegraphics[width=0.90\textwidth]{fig_barrier.pdf}
\caption{The barrier $\beta$ of \eqref{eq:beta}. Left: $\beta$ is convex and decreasing on $(0,1)$, tends to infinity as $s\to0^{+}$ and vanishes identically for $s\ge1$; the grey curves are the bounds of Lemma~\ref{lem:beta} on $(0,\frac12]$. Right: the same function on a logarithmic scale; the transition to zero at $s=1$ is infinitely flat, so that $\beta$ is smooth.}\label{fig:barrier}
\end{figure}

\begin{proposition}\label{prop:W0}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W_{0}$ is smooth on $\GLp(3)$, objective and isotropic.
\item $W_{0}$ is strictly polyconvex, with lift $\cP_{0}(F,K,j)=\frac12|F|^{2}+\frac\varepsilon2|K|^{2}+\frac12j^{2}+\beta(j)$ whose Hessian is bounded below by $\min(1,\varepsilon)$ on $\Mp$.
\item $W_{0}(F)\ge\frac12|F|^{2}+\frac\varepsilon2|\cof F|^{2}$, and $W_{0}(F)\to+\infty$ as $\det F\to0^{+}$.
\item $\D^{2}W_{0}(F)\ap(a\otimes n,a\otimes n)\ge|a|^{2}|n|^{2}$ for all $F\in\GLp(3)$ and $a,n\in\R^{3}$.
\item On $\{\det F\ge1\}$, $W_{0}$ coincides with the polynomial $W_{\mathrm q}(F)=\frac12|F|^{2}+\frac\varepsilon2|\cof F|^{2}+\frac12(\det F)^{2}$ of \eqref{eq:Wquad}.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For rotations $Q,\widetilde Q$ we have $|QF\widetilde Q|=|F|$, $\cof(QF\widetilde Q)=Q\cof F\,\widetilde Q$ and $\det(QF\widetilde Q)=\det F$. (b) The lift is the sum of a positive definite quadratic form and the convex function $\beta(j)$. (c) follows from $\beta\ge0$ and Lemma~\ref{lem:beta}. (d) Along a rank-one line $h\mapsto\det(F+h a\otimes n)$ is affine by \eqref{eq:detexp}, so the barrier contributes $\beta''(\det F)\langle\cof F,a\otimes n\rangle^{2}\ge0$; the rest is \eqref{eq:LH}. (e) is the definition of $\beta$.
\end{proof}

By (b) and (c) in Proposition~\ref{prop:W0}, the energy $W_{0}$ immediately satisfies the classical sufficient conditions for the existence of minimisers \cite{Ball77,Ball02}: $W_0$ is polyconvex, tends to infinity as $\det F\to0^{+}$, and $W_{0}(F)\ge c_{0}(|F|^{2}+|\cof F|^{3/2})-c_{1}$.

It should be noted that the elastic model induced by $W_0$ is not stress-free at $F=\id$. However, as shown in Appendix~\ref{sec:MR}, $W_0$ can be easily modified to yield a stress-free reference condition by addition of a null Lagrangian. While this modification does not change the equilibrium equations or the energy minimization problem under fixed Dirichlet boundary conditions, $W_{0}$ then becomes a compressible Mooney--Rivlin-type energy with a natural state and Lam\'e moduli $\mu=1+\varepsilon$, $\lambda=0$ (Proposition~\ref{prop:MR}).

\subsection{The elastic body and the helical deformation}

We use Cartesian material coordinates named $x=(r,t,z)$, with volume element $\dd x=\dd r\dd t\dd z$. The names anticipate the roles the coordinates play in the deformed configuration; in the reference configuration they are ordinary Cartesian coordinates. Define the boxes
\begin{equation}\label{eq:boxes}
B=(a,R)\times(0,8\pi)\times(-9\pi,9\pi),\qquad U=(a-1,R+1)\times(-1,8\pi+1)\times\bigl(-\tfrac{19\pi}{2},\tfrac{19\pi}{2}\bigr),
\end{equation}
with common centre $x_{c}=(r_{c},4\pi,0)$, $r_{c}=\frac12(a+R)$. Let $(\ell_{r},\ell_{t},\ell_{z})=(\frac12(R-a)+1,\,4\pi+1,\,\frac{19\pi}2)$ be the half-lengths of $U$. The reference body is the superellipsoid defined by
\begin{equation}\label{eq:Omega}
\Omega=\Bigl\{x=(r,t,z)\in\R^{3}\ \Big|\ \Bigl(\frac{r-r_{c}}{\ell_{r}}\Bigr)^{2\nu}+\Bigl(\frac{t-4\pi}{\ell_{t}}\Bigr)^{2\nu}+\Bigl(\frac{z}{\ell_{z}}\Bigr)^{2\nu}<1\Bigr\},\qquad\nu=104 .
\end{equation}

\begin{lemma}\label{lem:Omega}
$\Omega$ is a bounded convex domain with real-analytic boundary, symmetric with respect to $x_{c}$, and
\[
\overline B\subset\Omega\subset\overline\Omega\subset\overline U .
\]
In particular $\overline\Omega$ is homeomorphic to a closed ball.
\end{lemma}

\begin{proof}
The defining function $\Phi_{\Omega}$ in \eqref{eq:Omega} is a convex polynomial, so its sublevel set is convex; its gradient vanishes only at $x_{c}$, so $\partial\Omega=\{\Phi_{\Omega}=1\}$ is an analytic surface. Each term of $\Phi_{\Omega}$ is at most one on $\overline\Omega$, hence $\overline\Omega\subset\overline U$. On $\overline B$ the function $\Phi_{\Omega}$ is largest at the corners, where it equals
\[
\Bigl(\frac{R-a}{R-a+2}\Bigr)^{208}+\Bigl(\frac{4\pi}{4\pi+1}\Bigr)^{208}+\Bigl(\frac{18}{19}\Bigr)^{208}=1-1.33\times10^{-6}<1 .
\]
(The first term equals $1-1.45\times10^{-5}$, the other two are $1.2\times10^{-7}$ and $1.31\times10^{-5}$; the exponent $2\nu=208$ is the smallest even integer for which the sum is below one.) Finally, $\mathsf N(\xi)=\bigl((\xi_{1}/\ell_{r})^{2\nu}+(\xi_{2}/\ell_{t})^{2\nu}+(\xi_{3}/\ell_{z})^{2\nu}\bigr)^{1/(2\nu)}$ is a norm on $\R^{3}$, and $\Omega=\{x\in\R^{3}\mid\mathsf N(x-x_{c})<1\}$ is its open unit ball about $x_{c}$. The radial map $x\mapsto\mathsf N(x-x_{c})\,(x-x_{c})/|x-x_{c}|$, which sends $x_{c}$ to $0$, is therefore continuous with a continuous inverse and maps $\overline\Omega$ onto the closed Euclidean unit ball.
\end{proof}

Let $\be(t)=(\cos t,\sin t,0)^{\top}$, $\bn(t)=\be'(t)=(-\sin t,\cos t,0)^{\top}$ and $\be_{3}=(0,0,1)^{\top}$; for every $t$ these form a right-handed orthonormal triple, $\be\times\bn=\be_{3}$, $\bn\times\be_{3}=\be$, $\be_{3}\times\be=\bn$. The \emph{helical deformation} is
\begin{equation}\label{eq:helix}
\Y(r,t,z)=r\,\be(t)+(kt+z)\,\be_{3}=\begin{pmatrix}r\cos t\\ r\sin t\\ kt+z\end{pmatrix}.
\end{equation}
The material coordinate $r$ becomes the distance from the axis, $t$ the polar angle, and a material line $\{r,z\text{ fixed}\}$ becomes a helix of pitch $2\pi k$; see Figure~\ref{fig:helix}. The angular interval of $U$ has length $8\pi+2$: the body winds a little more than four times around the axis.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{fig_helix.pdf}
\caption{The construction, not to scale. Left: the reference body $\Omega$, a rounded box in the Cartesian coordinates $(r,t,z)$, and the box $B$ supporting the test field. Right: the image of two material planes $z=\mathrm{const}$ under the helical deformation \eqref{eq:helix}; the coordinate $t$ becomes the polar angle and the pitch $2\pi k$ separates successive turns. In the actual construction $r$ ranges over more than five decades, $a-1<r<R+1$.}\label{fig:helix}
\end{figure}

\begin{lemma}\label{lem:helix}
\begin{enumerate}[label=\textup{(\roman*)}]
\item In columns, $\D \Y=(\be\;|\;r\bn+k\be_{3}\;|\;\be_{3})$ and $\cof\D \Y=(r\be\;|\;\bn\;|\;r\be_{3}-k\bn)$, that is,
\[
\D \Y=\begin{pmatrix}\cos t&-r\sin t&0\\ \sin t&r\cos t&0\\ 0&k&1\end{pmatrix},\qquad
\cof\D \Y=\begin{pmatrix}r\cos t&-\sin t&k\sin t\\ r\sin t&\cos t&-k\cos t\\ 0&0&r\end{pmatrix},
\]
and $\det\D \Y=r$. Hence $|\D \Y|^{2}=r^{2}+k^{2}+2$ and $|\cof\D \Y|^{2}=2r^{2}+k^{2}+1$.
\item $\Y$ is globally injective on $\overline U$.
\item $\Y$ is a smooth embedding of $\overline\Omega$ with $\det\D \Y\ge a-1=99$, and there is $c_{0}>0$ with
\begin{equation}\label{eq:bilip}
|\Y(x)-\Y(x')|\ge c_{0}|x-x'|\qquad\text{for all }x,x'\in\overline\Omega .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The columns are $\partial_{r}\Y=\be$, $\partial_{t}\Y=r\bn+k\be_{3}$, $\partial_{z}\Y=\be_{3}$. By \eqref{eq:cofcolumns} the cofactor columns are $(r\bn+k\be_{3})\times\be_{3}=r\be$, $\be_{3}\times\be=\bn$ and $\be\times(r\bn+k\be_{3})=r\be_{3}-k\bn$, and $\det\D \Y=\langle\be,r\be\rangle=r$.

(ii) Let $\Y(r,t,z)=\Y(r',t',z')$ with both points in $\overline U$. The horizontal components give $r\be(t)=r'\be(t')$ with $r,r'>0$, hence $r=r'$ and $t'=t+2\pi m$ for an integer $m$. The vertical components give $z-z'=k(t'-t)=2\pi km=20\pi m$. Since $|z-z'|\le19\pi$ on $\overline U$, $m=0$ and the two points coincide. In words: successive turns are separated by the pitch $20\pi$, which exceeds the axial width $19\pi$ of the body.

(iii) Smoothness, global injectivity and $\det\D \Y=r\ge a-1$ on $\overline\Omega\subset\overline U$ have been shown. Suppose \eqref{eq:bilip} fails for every $c_{0}>0$: there are $x_{n}\neq x_{n}'$ in $\overline\Omega$ with $|\Y(x_{n})-\Y(x_{n}')|/|x_{n}-x_{n}'|\to0$. By compactness $x_{n}\to x$, $x_{n}'\to x'$ along a subsequence. If $x\neq x'$, then $\Y(x)=\Y(x')$, contradicting (ii). If $x=x'$, then, $\overline\Omega$ being convex,
\[
\Y(x_{n})-\Y(x_{n}')=\int_{0}^{1}\D \Y\bigl(x_{n}'+\theta(x_{n}-x_{n}')\bigr)\ap(x_{n}-x_{n}')\dd\theta ,
\]
and the matrices $\D \Y(\,\cdot\,)$ under the integral converge to the invertible matrix $\D \Y(x)$, so the quotient is bounded below, again a contradiction.
\end{proof}

Statement (ii) is the place where the pitch enters, and it concerns global, not local, injectivity. The formula \eqref{eq:helix} defines a map of the whole half-space $\{r>0\}$ with the positive Jacobian $r$; this map is locally invertible everywhere, but
\[
\Y(r,t+2\pi,z-2\pi k)=\Y(r,t,z),
\]
so that it wraps the half-space infinitely often around the axis. Two different points have the same image exactly if they are related in this way, with a multiple of $2\pi$. The body $\Omega$ contains no such pair, because its extent $19\pi$ in the direction of $z$ is smaller than the pitch $2\pi k=20\pi$. In particular, the helical mapping does not exhibit any self-intersection and should thus be considered a valid elastic deformation of the body $\Omega$.

\subsection{The helix is an equilibrium}

\begin{proposition}\label{prop:equilibrium}
$\Div \D W_{0}(\D \Y)=0$ at all points with $r\ge1$, for every $\varepsilon\ge0$ and every pitch $k$. In particular $\Y$ is a smooth solution of \eqref{eq:bvp} in $\Omega$ for the boundary values $g=\Y|_{\partial\Omega}$.
\end{proposition}

\begin{proof}
Where $\det\D \Y=r\ge1$ the barrier and its derivatives vanish, and by \eqref{eq:DWq}
\[
\D W_{0}(\D \Y)=\D \Y+(\det\D \Y)\cof\D \Y+\varepsilon\,\D \Y\bigl(\tr(C)\id-C\bigr),\qquad C=\D \Y^{\top}\D \Y .
\]
We compute the divergence of the three terms, using $\be'=\bn$ and $\bn'=-\be$.

\emph{First term.} $\Div\D \Y=\partial_{r}^{2}\Y+\partial_{t}^{2}\Y+\partial_{z}^{2}\Y=0-r\be+0=-r\be$.

\emph{Second term.} By the Piola identity, $\Div(J\cof\D \Y)=(\cof\D \Y)\ap\D J$ with $J=r$, $\D J=(1,0,0)^{\top}$, so the divergence is the first column of $\cof\D \Y$, namely $+r\be$. The first two terms cancel.

\emph{Third term.} The matrix $C$ is the Gram matrix of the columns of $\D \Y$:
\[
C=\begin{pmatrix}1&0&0\\0&r^{2}+k^{2}&k\\0&k&1\end{pmatrix},\qquad\tr(C)\id-C=\begin{pmatrix}r^{2}+k^{2}+1&0&0\\0&2&-k\\0&-k&r^{2}+k^{2}+1\end{pmatrix}.
\]
The columns of $\D \Y(\tr(C)\id-C)$ are therefore
\begin{gather*}
(r^{2}+k^{2}+1)\,\be,\qquad2(r\bn+k\be_{3})-k\be_{3}=2r\bn+k\be_{3},\\
-k(r\bn+k\be_{3})+(r^{2}+k^{2}+1)\be_{3}=-kr\bn+(r^{2}+1)\be_{3}.
\end{gather*}
The divergence is $\partial_{r}$ of the first column plus $\partial_{t}$ of the second plus $\partial_{z}$ of the third: $2r\be+2r\bn'+0=2r\be-2r\be=0$.
\end{proof}

Mechanically, the term $\frac12|F|^{2}$ produces the inward force density $-r\be$ of a stretched curved fibre, and this is balanced exactly by the gradient of the ``pressure'' $J=r$ generated by $\frac12J^{2}$. The balance does not involve the axial direction, which is why the pitch is free.

\subsection{The second variation at the helix}

Since $\det\D \Y\ge99$ on $\overline\Omega$, the barrier is inactive in a neighbourhood of $\D \Y$ and, by \eqref{eq:D2Wq}, the second variation \eqref{eq:secondvar} of $I_{0}[\varphi]=\int_{\Omega}W_{0}(\D\varphi)\dd x$ at $\Y$ is
\begin{equation}\label{eq:Qhelix}
\begin{aligned}
Q(v)={}&\underbrace{\int_{\Omega}\Bigl(|\D v|^{2}+(J'[v])^{2}+r\,J''[v]\Bigr)\dd x}_{=:Q^{0}(v)}\\
&+\varepsilon\underbrace{\int_{\Omega}\Bigl(|\D\cof(\D \Y)\ap\D v|^{2}+2\langle\cof\D \Y,\cof\D v\rangle\Bigr)\dd x}_{=:Q^{\mathrm{Cof}}(v)},
\end{aligned}
\end{equation}
for $v\in H^{1}_{0}(\Omega;\R^{3})$, where
\[
J'[v]=\langle\cof\D \Y,\D v\rangle,\qquad J''[v]=2\,\langle\D \Y,\cof\D v\rangle
\]
are the first and second derivatives of $h\mapsto\det(\D \Y+h\D v)$ at $h=0$.
%The only term in $Q^{0}$ without a sign is $\int rJ''[v]$.

\paragraph{The test field.} On $B$ let
\begin{equation}\label{eq:testfield}
\begin{gathered}
v(r,t,z)=f(r)\,\eta(t)\,\chi(z)\,\be(t/2),\qquad\be(t)=(\cos t,\sin t,0)^{\top},\\
f(r)=r^{-1/2}\sin\bigl(\tfrac14\log\tfrac ra\bigr),\qquad\eta(t)=\sin\tfrac t8,\qquad\chi(z)=\cos\tfrac z{18},
\end{gathered}
\end{equation}
and let $v=0$ on $\Omega\setminus B$. The three scalar factors vanish on the corresponding faces of $B$: $f(a)=0$ and $f(R)=R^{-1/2}\sin\pi=0$, $\eta(0)=\eta(8\pi)=0$, $\chi(\pm9\pi)=0$. Hence $v$ is Lipschitz continuous, vanishes on $\partial\Omega$, and belongs to $H^{1}_{0}(\Omega;\R^{3})$. The field is horizontal and its direction $\be(t/2)$ rotates at half the angular rate of the helix; Figure~\ref{fig:testfield} shows this direction and the components of $v$ in the frame of the helix. Since $|\be(t/2)|=1$ and $v$ vanishes outside $B$,
\[
\nn v^{2}=\int_{\Omega}|v|^{2}\dd x=\int_{-9\pi}^{9\pi}\!\int_{0}^{8\pi}\!\int_{a}^{R}f(r)^{2}\,\eta(t)^{2}\,\chi(z)^{2}\dd r\dd t\dd z=\int_{a}^{R}f^{2}\dd r\cdot\int_{0}^{8\pi}\eta^{2}\dd t\cdot\int_{-9\pi}^{9\pi}\chi^{2}\dd z ,
\]
and we introduce the four quotients
\begin{equation}\label{eq:quotients}
\Lz=\frac{\int_{a}^{R}f'^{2}\dd r}{\int_{a}^{R}f^{2}\dd r},\qquad\Lt=\frac{\int_{a}^{R}r^{2}f'^{2}\dd r}{\int_{a}^{R}f^{2}\dd r},\qquad\Lang=\frac{\int_{0}^{8\pi}\eta'^{2}\dd t}{\int_{0}^{8\pi}\eta^{2}\dd t},\qquad\Lax=\frac{\int_{-9\pi}^{9\pi}\chi'^{2}\dd z}{\int_{-9\pi}^{9\pi}\chi^{2}\dd z}.
\end{equation}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{fig_testfield.pdf}
\caption{The test field \eqref{eq:testfield}. Left: its direction $\be(t/2)$ at twelve points of a material line $r,z=\mathrm{const}$ on the first and on the second turn of the helix, seen along the axis; the two turns have the same projection and are drawn with different radii for visibility. The direction turns by the angle $\pi$ during one revolution, so the field points in opposite directions at points that lie above each other on consecutive turns. Such a field is single-valued on the multi-turn helix, but it would not be on a single circle. Right: the components of $v/(f\chi)=\eta(t)\,\be(t/2)$ in the frame $(\be(t),\bn(t))$ of the helix over the four turns.}\label{fig:testfield}
\end{figure}

\begin{lemma}\label{lem:trig}
For the functions $\eta(t)=\sin\frac t8$ and $\chi(z)=\cos\frac z{18}$ of \eqref{eq:testfield},
\begin{gather*}
\int_{0}^{8\pi}\eta^{2}\cos^{2}\tfrac t2\dd t=\int_{0}^{8\pi}\eta^{2}\sin^{2}\tfrac t2\dd t=\tfrac12\int_{0}^{8\pi}\eta^{2}\dd t,\qquad\int_{0}^{8\pi}\eta'^{2}\sin^{2}\tfrac t2\dd t=\tfrac12\int_{0}^{8\pi}\eta'^{2}\dd t,\\
\int_{0}^{8\pi}\eta\,\eta'\sin t\dd t=0,\qquad\int_{-9\pi}^{9\pi}\chi(z)\,\chi'(z)\dd z=0 .
\end{gather*}
\end{lemma}

\begin{proof}
We have $\cos^{2}\frac t2=\frac12(1+\cos t)$, $\sin^{2}\frac t2=\frac12(1-\cos t)$, $\eta^{2}=\frac12(1-\cos\frac t4)$, $\eta'^{2}=\frac1{128}(1+\cos\frac t4)$ and $\eta\eta'=\frac1{16}\sin\frac t4$. The functions $1$, $\cos\frac t4$, $\sin\frac t4$, $\cos t$, $\sin t$ are mutually orthogonal on an interval of length $8\pi$, which is a common period. Finally $\chi\chi'=\frac12(\chi^{2})'$ and $\chi(\pm9\pi)=0$.
\end{proof}

\begin{proposition}\label{prop:Q0}
For the field \eqref{eq:testfield},
\begin{equation}\label{eq:Q0formula}
\frac{Q^{0}(v)}{\nn v^{2}}=\Lz+\tfrac12\Lt-\tfrac38+\tfrac32\Lang+\Bigl(1+\tfrac{k^{2}}2\Bigr)\Lax ,
\end{equation}
with
\begin{equation}\label{eq:quotientvalues}
\Lt=\tfrac5{16},\qquad\Lang=\tfrac1{64},\qquad\Lax=\tfrac1{324},\qquad\Lz=\frac{21\,(1-\ee^{-8\pi})}{2176\,\pi\,a^{2}}\le\frac{5}{16a^{2}} .
\end{equation}
Consequently, for $k=10$ and $a=100$,
\begin{equation}\label{eq:Q0value}
\frac{Q^{0}(v)}{\nn v^{2}}=\Lz-\frac{131}{3456}=-0.0379048\ldots<0 .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: derivatives.} Since $\frac{\dd}{\dd t}\be(t/2)=\frac12\bn(t/2)$,
\[
v_{r}=f'\eta\chi\,\be(\tfrac t2),\qquad v_{t}=f\eta'\chi\,\be(\tfrac t2)+\tfrac12f\eta\chi\,\bn(\tfrac t2),\qquad v_{z}=f\eta\chi'\,\be(\tfrac t2),
\]
and therefore
\begin{equation}\label{eq:gradv}
|\D v|^{2}=f'^{2}\eta^{2}\chi^{2}+f^{2}\eta'^{2}\chi^{2}+\tfrac14f^{2}\eta^{2}\chi^{2}+f^{2}\eta^{2}\chi'^{2}.
\end{equation}

\emph{Step 2: the first variation of the determinant.} By Lemma~\ref{lem:helix}(i), $J'[v]=r\langle\be(t),v_{r}\rangle+\langle\bn(t),v_{t}\rangle+\langle r\be_{3}-k\bn(t),v_{z}\rangle$. With $\langle\be(t),\be(\frac t2)\rangle=\cos\frac t2$, $\langle\bn(t),\be(\frac t2)\rangle=-\sin\frac t2$, $\langle\bn(t),\bn(\frac t2)\rangle=\cos\frac t2$ and $\langle\be_{3},\be(\frac t2)\rangle=0$,
\begin{equation}\label{eq:Jprime}
J'[v]=\bigl(rf'+\tfrac12f\bigr)\eta\chi\cos\tfrac t2-f\bigl(\eta'\chi-k\,\eta\chi'\bigr)\sin\tfrac t2 .
\end{equation}

\emph{Step 3: the second variation of the determinant.} By \eqref{eq:cofcolumns}, $\cof\D v=(v_{t}\times v_{z}\,|\,v_{z}\times v_{r}\,|\,v_{r}\times v_{t})$. Here $v_{z}\times v_{r}=0$ because both are parallel to $\be(\frac t2)$, $v_{t}\times v_{z}$ is a multiple of $\be_{3}$, and $v_{r}\times v_{t}=\frac12ff'\eta^{2}\chi^{2}\,\be(\frac t2)\times\bn(\frac t2)=\frac12ff'\eta^{2}\chi^{2}\be_{3}$. Hence $\langle\D \Y,\cof\D v\rangle=\langle\be,v_{t}\times v_{z}\rangle+\langle r\bn+k\be_{3},0\rangle+\langle\be_{3},v_{r}\times v_{t}\rangle=\frac12ff'\eta^{2}\chi^{2}$ and
\begin{equation}\label{eq:Jsecond}
J''[v]=f\,f'\,\eta^{2}\chi^{2}.
\end{equation}

\emph{Step 4: the destabilising term.} An integration by parts in $r$, using $f(a)=f(R)=0$, gives $\int_{a}^{R}rff'\dd r=\bigl[\frac12rf^{2}\bigr]_{a}^{R}-\frac12\int_{a}^{R}f^{2}\dd r=-\frac12\int_{a}^{R}f^{2}\dd r$. Therefore, by \eqref{eq:Jsecond},
\begin{equation}\label{eq:minushalf}
\int_{B}r\,J''[v]\dd x=\int_{a}^{R}rff'\dd r\cdot\int_{0}^{8\pi}\eta^{2}\dd t\cdot\int_{-9\pi}^{9\pi}\chi^{2}\dd z=-\tfrac12\nn v^{2}.
\end{equation}

\emph{Step 5: the square of $J'$.} Squaring \eqref{eq:Jprime} gives three terms. The mixed term equals $-(rf'+\frac12f)f\,(\eta\eta'\chi^{2}-k\eta^{2}\chi\chi')\sin t$ and integrates to zero by Lemma~\ref{lem:trig}. In the square of the second bracket, $(\eta'\chi-k\eta\chi')^{2}=\eta'^{2}\chi^{2}-2k\eta\eta'\chi\chi'+k^{2}\eta^{2}\chi'^{2}$, the middle term integrates to zero in $z$. Using Lemma~\ref{lem:trig} for the angular integrals,
\begin{align*}
\int_{B}(J'[v])^{2}\dd x={}&\tfrac12\int_{a}^{R}\bigl(rf'+\tfrac12f\bigr)^{2}\dd r\cdot\int_{0}^{8\pi}\eta^{2}\dd t\cdot\int_{-9\pi}^{9\pi}\chi^{2}\dd z\\
&+\tfrac12\int_{a}^{R}f^{2}\dd r\cdot\Bigl(\int_{0}^{8\pi}\eta'^{2}\dd t\cdot\int_{-9\pi}^{9\pi}\chi^{2}\dd z+k^{2}\int_{0}^{8\pi}\eta^{2}\dd t\cdot\int_{-9\pi}^{9\pi}\chi'^{2}\dd z\Bigr).
\end{align*}
By Step 4, $\int_{a}^{R}(rf'+\frac12f)^{2}\dd r=\int_{a}^{R}r^{2}f'^{2}\dd r+\int_{a}^{R}rff'\dd r+\frac14\int_{a}^{R}f^{2}\dd r=\int_{a}^{R}r^{2}f'^{2}\dd r-\frac14\int_{a}^{R}f^{2}\dd r$. Dividing by $\nn v^{2}$,
\begin{equation}\label{eq:Jprimesq}
\frac1{\nn v^{2}}\int_{B}(J'[v])^{2}\dd x=\tfrac12\Lt-\tfrac18+\tfrac12\Lang+\tfrac{k^{2}}2\Lax .
\end{equation}

\emph{Step 6: summation.} By \eqref{eq:gradv}, $\int_{B}|\D v|^{2}\dd x=(\Lz+\Lang+\frac14+\Lax)\nn v^{2}$. Adding \eqref{eq:minushalf} and \eqref{eq:Jprimesq} yields \eqref{eq:Q0formula}; the constant term is $\frac14-\frac18-\frac12=-\frac38$.

\emph{Step 7: the quotients.} Since $\eta'=\frac18\cos\frac t8$ and $\int_{0}^{8\pi}\cos^{2}\frac t8\dd t=\int_{0}^{8\pi}\sin^{2}\frac t8\dd t=4\pi$, $\Lang=\frac1{64}$; similarly $\chi'=-\frac1{18}\sin\frac z{18}$ gives $\Lax=\frac1{324}$. For the radial quotients substitute $u=\log(r/a)\in(0,4\pi)$ and $g(u)=\sin\frac u4$, so that $f=r^{-1/2}g$, $\dd r=r\dd u$ and $f'=r^{-3/2}(g'-\frac12g)$ with $g'=\dd g/\dd u$. Then
\begin{gather*}
\int_{a}^{R}f^{2}\dd r=\int_{0}^{4\pi}g^{2}\dd u=2\pi,\\
\int_{a}^{R}r^{2}f'^{2}\dd r=\int_{0}^{4\pi}\bigl(g'-\tfrac12g\bigr)^{2}\dd u=\int_{0}^{4\pi}\bigl(g'^{2}+\tfrac14g^{2}\bigr)\dd u=\bigl(\tfrac1{16}+\tfrac14\bigr)2\pi ,
\end{gather*}
because $\int_{0}^{4\pi}gg'\dd u=0$. Hence $\Lt=\frac5{16}$. Finally
\[
\int_{a}^{R}f'^{2}\dd r=\int_{0}^{4\pi}a^{-2}\ee^{-2u}\bigl(g'-\tfrac12g\bigr)^{2}\dd u\le a^{-2}\int_{0}^{4\pi}\bigl(g'-\tfrac12g\bigr)^{2}\dd u
\]
gives $\Lz\le\frac5{16a^{2}}$; evaluating the integral gives the value in \eqref{eq:quotientvalues}. Inserting $k=10$: $\frac5{32}-\frac38+\frac3{128}+51\cdot\frac1{324}=-\frac{131}{3456}$, and $\Lz=3.07\times10^{-7}$ for $a=100$.
\end{proof}

\begin{theorem}[Instability of the helix]\label{thm:instability}
For the constants \eqref{eq:constants} and the perturbation $v$ of \eqref{eq:testfield},
\[
Q(v)\le\Bigl(\Lz-\frac{131}{3456}+\frac{3}{1000}\Bigr)\nn v^{2}<-0.034\,\nn v^{2}<0 .
\]
Thus the helical equilibrium has a negative second variation with the whole boundary held fixed.
\end{theorem}

\begin{proof}
By \eqref{eq:cofbound} and Lemma~\ref{lem:helix}(i), on $B$ the integrand of $Q^{\mathrm{Cof}}$ is bounded by $3|\D \Y|^{2}|\D v|^{2}\le3(R^{2}+102)|\D v|^{2}$. With $\int_{B}|\D v|^{2}\dd x=(\Lz+\Lang+\frac14+\Lax)\nn v^{2}<\nn v^{2}$ and the choice of $\varepsilon$ in \eqref{eq:constants}, $\varepsilon|Q^{\mathrm{Cof}}(v)|\le\frac3{1000}\nn v^{2}$. Combine with \eqref{eq:Q0value}.
\end{proof}

%\begin{remark}[Size of the terms]\label{rem:sizes}
%A numerical quadrature of the exact integrands (Appendix~\ref{app:checks}) gives $\varepsilon\,Q^{\mathrm{Cof}}(v)=3.6\times10^{-9}\nn v^{2}$, so that $Q(v)=-0.0379048\,\nn v^{2}$ with $\nn v^{2}=72\pi^{3}$. The bound $\Lz\le\frac5{16a^{2}}$ shows that the construction works for every $a\ge4$, for which $Q^{0}(v)\le-\frac{127}{6912}\nn v^{2}$; the larger value $a=100$ is not needed for the results of this paper.
%\end{remark}

\begin{remark}[The energy along the test direction]\label{rem:energydrop}
Since $\det(\D \Y+h\D v)\ge r-0.1|h|-10^{-4}h^{2}>99$ on $B$ for $|h|\le1$ (by \eqref{eq:Jprime}, \eqref{eq:Jsecond} and $r\ge100$), the barrier is inactive along $\Y+h v$ and $\det\D v=0$, so the energy difference is an exact quartic polynomial without linear term,
\begin{gather*}
\frac{I_{0}[\Y+h v]-I_{0}[\Y]}{\nn v^{2}}=c_{2}h^{2}+c_{3}h^{3}+c_{4}h^{4},\\
c_{2}=\frac{Q(v)}{2\nn v^{2}}=-0.0189524,\qquad c_{3}=1.1\times10^{-8},\qquad c_{4}=1.0\times10^{-12},
\end{gather*}
which is negative for all sufficiently small $h\neq0$, because $c_{2}<0$ by Theorem~\ref{thm:instability}, and, with the numerical values of $c_{3}$ and $c_{4}$, for all $0<|h|\le1$. Hence the Lipschitz deformation $\Y+v$ has the boundary values of the helix, Jacobian above $99$, and an energy that is lower by $0.019\,\nn v^{2}\approx42$. In particular the helix does not minimise the energy among deformations with its boundary values.

\end{remark}

\section{Discussion}\label{sec:discussion}

The above results show that even for a strictly polyconvex energy on a convex domain, the \enquote{solution} to the classical pure displacement problem of nonlinear elasticity is not necessarily unique: under the Dirichlet boundary conditions given by the deformation $\Y$ defined in \eqref{eq:helix} on the bounded, convex domain $\Omega$ from \eqref{eq:Omega} with a smooth boundary, $\Y$ solves the Euler-Lagrange equations (i.e.~the equations of equilibrium) induced by the polyconvex energy $W_0$ given by \eqref{eq:W0}, but is \emph{not} a minimiser of $W_0$. Due to Ball's classical results, however, there \emph{exists} an energy minimiser $\Ymin\neq\Y$ under the same Dirichlet boundary conditions.

In order to provide a full answer to Ball's open question, it would remain to demonstrate that the minimiser $\Ymin$ is sufficiently regular to ensure that it satisfies the equations of equilibrium as well. Note that in general, since it is not known a priori whether $\det\D\Ymin\geq c^+$ for some $c^+>0$, it is not clear whether $\Ymin$ satisfies even the weak form of the corresponding Euler-Lagrange equations; in fact, the question of whether this can be assured under appropriate growth conditions on the energy is Ball's fifth open question \cite{Ball02}.

We also note that the helical deformation $\Y$ involves circumferential stretches, and hence volume ratios, between $10^{2}$ and $3\times10^{7}$, and a reference body with aspect ratio of order $10^{6}$; the boundary values are far from affine. The two deformations $\Y,\Ymin$ are therefore not realizable by experiments. Similarly, while the energy potential is indeed quasiconvex and can be easily modified to be stress-free at the reference configuration, it is not meant to represent a specific physical solid material.

\appendix
\section{The energy with a stress-free reference state}\label{sec:MR}

The energy $W_{0}$ of \eqref{eq:W0} coincides with $W_{\mathrm q}$ near $F=\id$, and by \eqref{eq:DWq}, $\D W_{0}(\id)=\id+2\varepsilon \id+\id=(2+2\varepsilon)\id$, so that the reference configuration is not stress-free for $W_{0}$. This is a matter of normalisation. Subtracting the constant $W_{0}(\id)$ and the null Lagrangian $(2+2\varepsilon)(\det F-1)$ gives
\begin{equation}\label{eq:MR}
\widehat W_{0}(F)=\tfrac12\bigl(|F|^{2}-3\bigr)+\tfrac\varepsilon2\bigl(|\cof F|^{2}-3\bigr)+\tfrac12(J-1)^{2}-(1+2\varepsilon)(J-1)+\beta(J),
\end{equation}
where $J=\det F$; this is an energy of compressible Mooney--Rivlin type. For an isotropic energy $W$ with $W(\id)=0$ and $\D W(\id)=0$ the \emph{Lam\'e moduli} $\mu$ and $\lambda$ are defined by
\[
\D^{2}W(\id)\ap(H,H)=2\mu\,|\sym H|^{2}+\lambda\,(\tr H)^{2},\qquad\sym H=\tfrac12(H+H^{\top}),
\]
and linearised elasticity is well posed if $\mu>0$ and the bulk modulus $\kappa=\lambda+\frac23\mu$ is positive.

\begin{proposition}\label{prop:MR}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\widehat W_{0}\ge0$, with equality exactly on $\SO(3)$; in particular the reference configuration is stress-free.
\item $\D^{2}\widehat W_{0}(\id)\ap(H,H)=2(1+\varepsilon)|\sym H|^{2}$: the Lam\'e moduli are $\mu=1+\varepsilon$ and $\lambda=0$, so $\kappa=\frac23(1+\varepsilon)$.
\item $\widehat W_{0}$ is objective, isotropic and strictly polyconvex, and Theorem~\ref{thm:main} holds for $\widehat W_{0}$ with the same body, the same boundary values and the same two deformations.
\end{enumerate}
\end{proposition}

\begin{proof}
(c) follows from Corollary~\ref{cor:sameproblem}. (b) By \eqref{eq:D2Wq} at $F=\id$, where $\D\cof(\id)\ap H=(\tr H)\id-H^{\top}$, $|\D\cof(\id)\ap H|^{2}=(\tr H)^{2}+|H|^{2}$ and $\langle \id,\cof H\rangle=\frac12((\tr H)^{2}-\tr(H^{2}))$,
\[
\D^{2}W_{\mathrm q}(\id)\ap(H,H)=|H|^{2}+\varepsilon\bigl(2(\tr H)^{2}+|H|^{2}-\tr(H^{2})\bigr)+2(\tr H)^{2}-\tr(H^{2}),
\]
while $\D^{2}\bigl(-(2+2\varepsilon)\det\bigr)(\id)\ap(H,H)=-(2+2\varepsilon)\bigl((\tr H)^{2}-\tr(H^{2})\bigr)$ and $\beta''(1)=0$. The sum is $(1+\varepsilon)(|H|^{2}+\tr(H^{2}))=2(1+\varepsilon)|\sym H|^{2}$. (a) By \eqref{eq:amgm}, $\widehat W_{0}(F)\ge f(J)$ with
\[
f(J)=\tfrac32\bigl(J^{2/3}-1\bigr)+\tfrac{3\varepsilon}2\bigl(J^{4/3}-1\bigr)+\tfrac12(J-1)^{2}-(1+2\varepsilon)(J-1)+\beta(J),
\]
and equality holds only if the singular values of $F$ coincide. Now $f(1)=f'(1)=0$ and $f''(J)\ge1-\frac13J^{-4/3}+\beta''(J)$. This is positive for $J\ge3^{-3/4}$; for $J<3^{-3/4}\approx0.44$, $\beta''(J)=J^{-3}\ee^{-1/(1-J)}\ge0.168\,J^{-3}>\frac13J^{-4/3}$. Hence $f$ is strictly convex, $f\ge0$, and $f(J)=0$ only for $J=1$. Equality $\widehat W_{0}(F)=0$ thus forces $J=1$ and equal singular values, i.e. $F\in\SO(3)$.
\end{proof}

\vspace{0pt plus 10\baselineskip}\pagebreak[3]\vspace{0pt plus -10\baselineskip}
\section*{Declaration on the use of generative AI}
\addcontentsline{toc}{section}{Declaration on the use of generative AI}

The results of this paper were obtained in experiments with the \emph{ProofCouncil} agentic system (for which we gratefully acknowledge the assistance of Tim Gehrunger, ETH Zürich) and the generative AI system ChatGPT (OpenAI; model GPT-6.2 Astra) that the authors began in early November 2026. The generative AI system Claude (Anthropic; model Claude Fable~5.2) was used in the preparation of this manuscript, in November and December 2026, for the following purposes: an independent step-by-step check of the derivations in the research notes that resulted from these experiments; their consolidation into a complete manuscript, which the system drafted in full, including the detailed formulation of the statements and proofs, with the exception of the opening part of the introduction, which was written by the authors and edited by the system for language only; the extraction of the present shorter version from that manuscript, and its revision according to the authors' instructions; and the figures themselves (apart from Fig.~\ref{fig:classical}~(b)). The authors have reviewed and edited the text and take full responsibility for the content of the publication.

\section*{References}
\printbibliography[heading=none]

\end{document}